\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,65,96}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Identifying rewards and information costs from constrained choice},pdfauthor={Etsuo Kato}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemmaA}{Lemma}

\title{\vspace{-1.7em}\bfseries Identifying rewards and information costs\\from constrained choice}
\author{Etsuo Kato}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We observe how a distribution on three actions changes with the positive prior when the decision maker minimizes relative entropy minus a fixed linear reward subject to a fixed interior mean of a statistic taking three distinct values. We classify the finite convex $f$-divergences and reward contrasts that rationalize these choices. A nonzero generating contrast determines the cost and contrast up to a common positive scale, apart from the zero objective allowed by ties. For zero generating contrast, an additional total variation cost can be offset by a middle-action bonus for all priors exactly when the sites are equally spaced and the target is the middle site.

For nonzero contrast, priors whose reward-adjusted mean lies below the target suffice after orienting the statistic so the target is at or above the middle site. The observed choices may also be confined to an arbitrarily short interval next to the endpoint where the action with the lowest statistic in this orientation receives zero probability. For zero contrast we characterize the additional ambiguity under this restriction.

For two experiments on the same actions, suppose the targets are interior and the statistics are linearly independent modulo constants. With all positive priors, ordinary KL projections force the cost to be proportional to KL and the reward to be constant exactly when at least one experiment has three distinct sites and either unequal gaps or a target different from the middle site. For a common nonconstant generating reward, one three-valued statistic suffices to identify cost and reward up to a common nonnegative scale and an additive reward constant. Identification can fail when both statistics are binary.

\end{abstract}
\par\normalsize

\section{Experiment and identification question}

A reward for one action can sometimes compensate exactly for a change in information cost. For instance, on sites $(-1,0,1)$ with mean zero, adding a total variation penalty of size $J$ and paying $J/2$ for the middle action preserves every ordinary relative-entropy projection. Does such compensation remain possible when the observed choices already reflect a reward difference along the constraint?

\subsection*{The feasible line}

Let $p$ be a strictly positive probability vector on three actions. In the single-experiment results the statistic takes three distinct values and its prescribed mean lies strictly between the extreme values. Translate the middle site to zero, reflect if the mean is negative, and label actions in increasing order of the resulting statistic. Write
\[
s=(-a,0,b),\qquad a,b>0,\qquad 0\le m<b.
\]
We call $m=0$ centered and $m>0$ off-center. Put
\[
\lambda=\frac b{a+b},\quad \rho=\frac a{a+b},\quad
r=\frac mb,\quad d=1-r.
\]
The strictly positive laws of mean $m$ are exactly
\[
q(t)=(\lambda t,d-t,r+\rho t),\quad 0<t<d,\qquad
v=q'(t)=(\lambda,-1,\rho).
\]
For a fixed reward $R\in\mathbb R^3$, the \textbf{contrast} is
$K=v\cdot R=\frac{d}{dt}(R\cdot q(t))$. Two rewards give the same contrast precisely when they differ by an element of $\operatorname{span}\{\mathbf 1,s\}$.

\subsection*{Observations and candidates}

For a finite convex $f:(0,\infty)\to\mathbb R$ with $f(1)=0$, define
\[
D_f(q\Vert p)=\sum_i p_i f(q_i/p_i),\qquad
D_{\mathrm{KL}}(q\Vert p)=\sum_i q_i\log(q_i/p_i).
\]
For a fixed generating contrast $k\in\mathbb R$ in units of KL cost, observe
\[
t_k^*(p)=\arg\min_{0<t<d}\{D_{\mathrm{KL}}(q(t)\Vert p)-kt\},
\qquad q_k^*(p)=q(t_k^*(p)).
\]
The derivative of the objective is $v\cdot\log(q(t)/p)-k$. It increases strictly from $-\infty$ to $+\infty$, so the observation is well defined. In particular, $k=v\cdot\log(q_k^*(p)/p)$ can be read from one observation under this model.

A candidate $(f,K)$ \textbf{rationalizes} a collection of tests if, for every tested $p$,
\[
t_k^*(p)\in\arg\min_{0<t<d}\{D_f(q(t)\Vert p)-Kt\}.
\]
Both $f$ and $K$ stay fixed across priors. Ties are allowed. The scale zero therefore has to be included. An affine addition $A(u-1)$ to $f$ has no effect on the divergence.

\subsection*{Test direction}

We reserve $k$ for the generating contrast and $K$ for the candidate contrast. Call the choices at $k=0$ \textbf{ordinary projections} and write $t^*=t_0^*$ and $q^*=q_0^*$. For any $k$ put
\[
\widetilde p_i=\frac{p_i e^{-k\mathbf 1_{\{i=2\}}}}{\sum_j p_j e^{-k\mathbf 1_{\{j=2\}}}}.
\]
Since $q_2(t)=d-t$, replacing $p$ by $\widetilde p$ in the ordinary KL objective gives the generating objective plus a constant in $t$. This change of prior applies to the generating model only.

Fix $0<T\le d$. An \textbf{upward test} satisfies $\widetilde p\cdot s<m$ and $t_k^*(p)<T$. At $k=0$ this uses the original prior. Although the definition involves $k$, one observed pair $(p,q_k^*(p))$ determines $k$ under the generating model, so the direction can be classified after observation. In fact,
\[
\widetilde p\cdot s=\frac{p\cdot s}{1-p_2+p_2e^{-k}}.
\]
When $m=0$ the direction therefore depends only on the sign of $p\cdot s$. For $m>0$ the adjustment can change which side of the target contains the prior mean. Before reflection, a target below the middle site requires adjusted means above the target.

\subsection*{Related work}

Csiszár \cite{Cs} studies axioms for inference under linear constraints. Bec, Le Corre and Garivier \cite[Theorem 10]{BLG} characterize KL through compatibility of moment matching and projection in generalized exponential families under smoothness and strict convexity assumptions. Here the mean is fixed and the candidate may have corners. In this notation \cite[Theorem 1]{H} shows that for $k=K=0$, all upward tests at any fixed $T$ force $f(u)=c\,u\log u+A(u-1)$ with $c\ge0$. We allow an unknown candidate contrast and then a nonzero generating contrast. The proofs below are self-contained.

Caplin, Dean and Leahy \cite{CDL} characterize information costs from behavior in rational inattention. Bloedel, Denti and Pomatto \cite[Section 7, Propositions 6–8]{BDP} study identification of Csiszár information costs in symmetric betting tasks with equally likely states. At a fixed difficulty, even the entire curve of success probabilities as a function of the prize need not identify the cost transformation. Under their Assumption 3 and essential smoothness, Proposition 7 identifies the normalized transformation from these curves across difficulty levels. Their proof recovers the derivative of its convex conjugate by taking the fraction of winning actions to zero and to one. Proposition 8 characterizes the inverse response function and establishes identification from it. In their cost formula \cite[equation (10)]{BDP}, the reference distribution $\alpha$ is chosen by minimization and need not equal the unconditional distribution of signals. Here $p$ is supplied externally. Within each experiment the actions and mean constraint stay fixed, the reward is fixed and unknown, and we observe a constrained choice distribution for each prior. We allow nonsmooth generators and ask which candidates reproduce the choices of a KL model.

Work on inverse reinforcement learning \cite{CCS,Ro,SK,SKT} examines reward equivalence and identification across environments. Section 5 records the corresponding elementary rank criterion once the form of the cost is known.

\section{A common functional equation}

For $0<t<T$ and $\theta\in\mathbb R$, set
\[
Z(t,\theta)=\lambda t e^{a\theta}+(d-t)e^k+(r+\rho t)e^{-b\theta},
\qquad
p_i=\frac{q_i(t)e^{-\theta s_i+k\mathbf 1_{\{i=2\}}}}{Z(t,\theta)}.
\]
Write the three log ratios $\log(q_i(t)/p_i)$ as
\[
x=z+k-a\theta,\qquad z=\log Z-k,\qquad y=z+k+b\theta.
\]
Then $\lambda x+\rho y-z=k$, so $t=t_k^*(p)$. Conversely, the first-order condition gives this same relation, and taking $\theta=(y-x)/(a+b)$ recovers the parametrization. For fixed $t$, put $Z_0=\sum_i q_i(t)e^{-\theta s_i}$. Then $\widetilde p_i=q_i(t)e^{-\theta s_i}/Z_0$, and $-\partial_\theta\log Z_0=\widetilde p\cdot s$ decreases strictly from its value $m$ at $\theta=0$ as $\theta$ increases, since $\partial_\theta^2\log Z_0=\operatorname{Var}_{\widetilde p}(s)>0$. Thus upward tests correspond exactly to $\theta>0$ and $0<t<T$.

Convexity gives the necessary and sufficient condition
\[
K\in\lambda\partial f(e^x)+\rho\partial f(e^y)-\partial f(e^z). \tag{1}
\]
The operations are sums and scalar multiples of intervals. The subgradient sum rule applies since the summands are finite in a neighborhood of $t$.

\begin{lemmaA}[affine slopes]\label{res:A}
Let $I$ be an open interval on which
\[
B(\theta)=\partial_t Z=\lambda e^{a\theta}+\rho e^{-b\theta}-e^k
\]
never vanishes. Suppose (1) holds throughout $(0,T)\times I$. Then $\varphi(h)=f'_+(e^h)$ is affine on each of the ranges of $x,y,z$ over this rectangle. The slopes coincide and are nonnegative. The intercepts agree on overlapping ranges.
\end{lemmaA}

\begin{proof} The map $(t,\theta)\mapsto(x,y)$ has Jacobian determinant $(a+b)B(\theta)/Z$. Its image $U$ is open and connected. On $U$ we have $z=\lambda x+\rho y-k$. A finite convex function has at most countably many corners, so outside a countable union of lines (1) becomes
\[
\lambda\varphi(x)+\rho\varphi(y)-\varphi(\lambda x+\rho y-k)=K. \tag{2}
\]
In fact (2) holds \textbf{everywhere} on $U$. For any $(x,y)\in U$, take $\delta\downarrow0$ with $(x+\delta,y+\delta)\in U$. All three arguments increase by $\delta$, since $\lambda+\rho=1$. Only countably many shifts hit a corner in any argument. Along a sequence avoiding them, right continuity of $\varphi$ gives (2) at the original point.

This is a Pexider equation on a connected open set after rescaling the variables to $(\lambda x,\rho y)$, a setting studied by Radó and Baker \cite{RB}. We give an elementary argument for this monotone case. Fix $(x_0,y_0)\in U$ and write $z_0=\lambda x_0+\rho y_0-k$. Choose $\eta>0$ so that $(x_0+u/\lambda,y_0+w/\rho)\in U$ for $|u|,|w|<\eta$. Subtracting the identities for increments $(u,0)$ and $(0,w)$ from those for $(u,w)$ and $(0,0)$ gives
\[
g(u+w)=g(u)+g(w),\qquad g(\xi)=\varphi(z_0+\xi)-\varphi(z_0)\quad (|\xi|<2\eta).
\]
For $0<h_0<\eta$, repeated addition gives $g(qh_0)=qg(h_0)$ for rational $|q|\le1$, using $g(-\xi)=-g(\xi)$ for $|\xi|<\eta$. Monotonicity and density give $g(\xi)=c\xi$ on $(-h_0,h_0)$ with $c\ge0$. Using only one increment at a time in (2) now gives the same slope near $x_0$ and $y_0$. The common slope is locally constant on $U$ and hence constant. Each of the three ranges is an open interval as the image of $U$ under a nonconstant affine functional. On each, $\varphi(h)-ch$ is locally constant and thus constant. Overlap identifies the corresponding constants. \end{proof}

\section{Ordinary projections}

\begin{theorem}\label{res:1}
Let $k=0$ and fix any $0<T\le d$. The pairs $(f,K)$ rationalizing all upward tests are exactly
\[
f(u)=c\,u\log u+A(u-1)+J(u-1)_+,\qquad c,J\ge0,\quad A\in\mathbb R,
\]
subject to the following conditions.

\begin{itemize}
\item If $m>0$, then $J=K=0$.
\item If $m=0$, then $K=-\lambda J$.
\end{itemize}

For rationalization of all positive priors, impose also $K=-\rho J$ when $m=0$. Thus a positive $J$ survives all priors exactly when $m=0$ and $a=b$, with $K=-J/2$. In either test collection, every tested choice is unique exactly when $c>0$.
\end{theorem}

\begin{proof} On $I=(0,\infty)$ strict Jensen gives $B>0$ since $\lambda a=\rho b$. We have $x<0<y$ because $e^x$ and $e^y$ are the smallest and largest of three distinct ratios of weighted mean one under $p$. Both log ratios tend to zero as $\theta\downarrow0$. For fixed $t$, $y\to\infty$ and $x\to\log(\lambda t)$ as $\theta\to\infty$. Taking $t$ arbitrarily small shows that the ranges are exactly $(-\infty,0)$ and $(0,\infty)$.

Lemma~\ref{res:A} yields $\varphi(h)=ch+C_\pm$ on the two half-lines, with $c\ge0$. The jump is $J=C_+-C_-=f'_+(1)-f'_-(1)\ge0$. Integrating the derivative on both sides of one and using $f(1)=0$ gives the asserted form with $A=C_--c$.

If $m>0$, then $Z(t,0)=1$, $\partial_\theta Z(t,0)=-m$ and $Z(t,\theta)\to\infty$ as $\theta\to\infty$. Hence the range of $z$ contains a neighborhood of zero. Lemma~\ref{res:A} forces $J=0$, and (2) gives $K=0$. If $m=0$, strict Jensen gives $z>0$ for every nonzero tilt. For $\theta>0$, (2) gives $K=-\lambda J$. For $\theta<0$ the outer signs reverse, giving $K=-\rho J$ when those tests are included.

Conversely, the hinge contributes
\[
\sum_i p_i(q_i/p_i-1)_+=\tfrac12\sum_i|q_i-p_i|=\mathrm{TV}(q,p).
\]
In the centered case its derivative along $v$ at the observation is $-1+\rho=-\lambda$ for positive tilts and $-1+\lambda=-\rho$ for negative tilts. Multiplication by $J$ cancels the reward derivative in each required case. At zero tilt $p=q(t)$ and $\mathrm{TV}(q(t'),p)=|t'-t|$, so $|K|\le J$ suffices. The KL term is minimized at the observation. These conditions suffice by convexity.

For $c>0$ strict convexity gives uniqueness. If $c=J=0$ the objective is constant. If $c=0<J$, then $m=0$ and at each tested $\theta\ne0$ all ratios differ from one. The objective is affine with zero slope near the observation, precluding uniqueness. \end{proof}

\medskip\noindent\textbf{Remark (uniqueness at a single prior).} Every upward test has nonzero tilt, so uniqueness at any one of them forces $c>0$. In the all-prior classification, a zero-tilt observation alone need not have this implication. Take $m=0$, $a=b$, $c=0<J$ and $K=-J/2$. At $p=q(t)$ the increase in the candidate objective from $t$ to $t'$ is
\[
J|t'-t|-K(t'-t)\ \ge\ \tfrac J2|t'-t|.
\]
Thus the minimizer is unique at this prior even though every nonzero tilt gives a tie. For a nonzero generating contrast, Theorem~\ref{res:3} rules out this distinction.

\subsection*{Changing the experiment}

For $s=(-1,0,2)$ and $m=0$, opposite directions require $-2J/3$ and $-J/3$. No fixed contrast realizes both for $J>0$. Off-center, testing only $p\cdot s\ge m>0$ fails even with zero reward \cite[Proposition 4]{H}. Indeed $\theta\le0$, so the smallest ratio is $q_3^*/p_3>r$. Adding $(r-u)_+^2$ to $u\log u$ adds a nonnegative cost vanishing at every tested solution.

\begin{corollary}[two ordinary projections]\label{res:2}
Consider two experiments on the same three labeled actions with interior targets and linearly independent $\mathbf 1,s^{(1)},s^{(2)}$. Each statistic may take two or three distinct values. The following are equivalent.

\begin{enumerate}
\item The common pairs $(f,R)$ rationalizing both ordinary KL projections for all positive priors are precisely those with $D_f=cD_{\mathrm{KL}}$ and $R=\gamma\mathbf 1$ for some $c\ge0$ and $\gamma\in\mathbb R$.
\item At least one experiment has three distinct sites and, in that same experiment, either the consecutive gaps are unequal or the target differs from the middle site.
\end{enumerate}
\end{corollary}

\begin{proof} In the original action labels let $v_j$ be a nonzero feasible tangent for experiment $j$, using the normalization of Section 1 whenever there are three sites. Then
\[
v_j^\perp=\operatorname{span}\{\mathbf 1,s^{(j)}\},\qquad
v_1^\perp\cap v_2^\perp=\operatorname{span}\{\mathbf 1\}.
\]
Consequently $R\mapsto(v_1\cdot R,v_2\cdot R)$ has kernel equal to the constants and rank two.

Suppose condition 2 holds. Theorem~\ref{res:1} in the indicated experiment forces $J=0$, so the common cost is $cD_{\mathrm{KL}}$. At each ordinary projection the KL derivative along the feasible line vanishes. Stationarity of the candidate therefore gives $v_j\cdot R=0$ in both experiments, including one with a binary statistic. Thus $R$ is constant. Conversely, every pair of this form preserves the ordinary projections.

Now suppose condition 2 fails. Each experiment is either binary or has three equally spaced sites with target at the middle site. Fix $J>0$ and take
\[
f(u)=u\log u+J(u-1)_+.
\]
Prescribe $v_j\cdot R=-J/2$ for each three-site experiment and $v_j\cdot R=0$ for each binary experiment. Rank two guarantees a common reward realizing both prescriptions, unique up to an additive constant. Theorem~\ref{res:1} handles every three-site experiment. In a binary experiment the constraint fixes the total mass $\mu$ of the two actions $i,\ell$ sharing a site, and the reward is constant along the feasible line. Jensen's inequality gives
\[
p_i f(q_i/p_i)+p_\ell f(q_\ell/p_\ell)
\ \ge\ (p_i+p_\ell) f\bigl(\mu/(p_i+p_\ell)\bigr).
\]
Equality holds at $q_i/p_i=q_\ell/p_\ell$, the ordinary KL choice. The remaining coordinate is fixed. Thus both experiments are rationalized, even with unique choices by strict convexity. Yet the cost is not proportional to KL. Indeed, fix a positive prior $p$ and any nonzero direction $w$ with $\sum_i w_i=0$. For sufficiently small $|t|$,
\[
D_f(p+tw\Vert p)-D_{\mathrm{KL}}(p+tw\Vert p)
=J\,\mathrm{TV}(p+tw,p)=\tfrac J2|t|\sum_i|w_i|.
\]
The right side has a corner at $t=0$, whereas every multiple of the KL divergence is differentiable there. This disproves condition 1. \end{proof}

\medskip\noindent\textbf{Example (repeated sites).} The following pair illustrates why condition 2 in Corollary~\ref{res:2} is necessary. Take $s^{(1)}=(-1,0,1)$ at mean zero and $s^{(2)}=(0,0,1)$ at any mean in $(0,1)$. The independence condition holds, but the only three-site experiment is centered and equally spaced. Take the generator of Theorem~\ref{res:1} with $c,J>0$ and $R=(0,0,-J)$. The first contrast is $-J/2$. The second constraint fixes $q_3$, hence also the reward. Jensen's inequality minimizes the remaining cost at $q_1/p_1=q_2/p_2$, exactly the KL choice. The two experiments therefore retain the ambiguity.

\medskip\noindent\textbf{Remark (centered, equally spaced experiments).} For middle action $i$, the required equation is
\[
R_i-\tfrac12\sum_{\ell\ne i}R_\ell=J/2.
\]
For middle actions 1 and 2, $R=(J,J,0)$ works with the generator of Theorem~\ref{res:1} having the same hinge coefficient $J\ge0$. With all three middle actions, summing the equations gives $0=3J/2$, and then all rewards coincide.

\section{Choices generated by a nonzero contrast}

\begin{theorem}\label{res:3}
Let $k\ne0$ and fix any $0<T\le d$. A pair $(f,K)$ rationalizes all upward tests if and only if
\[
f(u)=c\,u\log u+A(u-1),\qquad K=ck,\qquad c\ge0,\quad A\in\mathbb R.
\]
The same classification holds if all positive priors with $t_k^*(p)<T$ are tested. For such a pair, uniqueness at even one tested prior is equivalent to $c>0$ and implies uniqueness at every positive prior.
\end{theorem}

\begin{proof} Assume rationalization on the upward tests. We use only $0<t<T$ and $\theta>0$. At the boundary $\theta=0$ the common outer log ratio is
\[
w(t)=x(t,0)=y(t,0)=\log\bigl(r+t+(d-t)e^k\bigr)
=\log\bigl(1+(d-t)(e^k-1)\bigr).
\]
Use $w(0)$ and $w(T)$ for the continuous endpoint values. For fixed $t$,
\[
\partial_\theta x=-p\cdot s-a<0,\qquad
\partial_\theta y=b-p\cdot s>0,
\]
since $p$ is strictly positive. As $\theta\to\infty$, $Ze^{-a\theta}\to\lambda t$, so $x\to\log(\lambda t)$ and $y,z\to\infty$.

\emph{Negative contrast.} If $k<0$, Jensen gives $B(\theta)\ge1-e^k>0$. Apply Lemma~\ref{res:A} on $(0,\infty)$. The $x$-range is an interval with supremum $w(T)$ because $w$ increases strictly, and with infimum $-\infty$ by taking $t$ arbitrarily small. The $y$-range is $(w(0),\infty)$. These open intervals overlap since $w(0)<w(T)$ and together cover $\mathbb R$. Thus $\varphi$ has one affine formula everywhere.

\emph{Positive contrast.} Here $w(t)>0$ for $0<t<T$ and
\[
w'(t)=\frac{1-e^k}{1+(d-t)(e^k-1)}<0.
\]
Since $B(0)=1-e^k<0$, $B'(\theta)=\lambda a(e^{a\theta}-e^{-b\theta})>0$ for $\theta>0$, and $B(\theta)\to\infty$, there is exactly one positive zero $\beta$. At that tilt the coefficient of $t$ in $Z$ vanishes. Thus
\[
z_\beta=\log(d+r e^{-b\beta-k}),\qquad
x_\beta=z_\beta+k-a\beta,\qquad y_\beta=z_\beta+k+b\beta
\]
are independent of $t$. We have $x_\beta<z_\beta\le0$ because $e^k=\lambda e^{a\beta}+\rho e^{-b\beta}<e^{a\beta}$ and $d+r=1$. Since $e^{y_\beta}=d e^{k+b\beta}+r>d e^k+r=e^{w(0)}$, the full ordering is
\[
x_\beta<z_\beta\le0\le w(T)<w(0)<y_\beta.
\]
The two weak inequalities allow $m=0$ and $T=d$, respectively.

\emph{Step 1. The interval $0<\theta<\beta$.} Lemma~\ref{res:A} applies since $B<0$. At fixed $t$ the outer ranges are $(x_\beta,w(t))$ and $(w(t),y_\beta)$. Taking unions gives
\[
X_1=(x_\beta,w(0)),\qquad Y_1=(w(T),y_\beta).
\]
Their intersection is $(w(T),w(0))$, nonempty even for arbitrarily small $T>0$. Also $z_\beta\in X_1$, including when $m=0$ and $z_\beta=0$. For any fixed $t$, $z(t,\theta)\to z_\beta$ as $\theta\uparrow\beta$, so the first $z$-range meets $X_1$. All three formulas coincide with one $L(h)=ch+C$. Substitution into (2) gives $K=ck$.

\emph{Step 2. The interval $\theta>\beta$.} Lemma~\ref{res:A} applies again, now with $B>0$. At any fixed $t$, continuity and the limits $z_\beta$ and $+\infty$ imply that the second $z$-range contains $(z_\beta,\infty)$. No monotonicity of $z$ is needed. This range overlaps $X_1$ on at least $(z_\beta,w(0))$, so its affine formula agrees with $L$ on the entire range. Also $y>y_\beta>0\ge z_\beta$, hence $\varphi(y)=L(y)$. By the pointwise identity (2),
\[
\lambda(\varphi(x)-L(x))=K-ck=0.
\]
For fixed $t$ the second $x$-range is $(\log(\lambda t),x_\beta)$. Their union is $(-\infty,x_\beta)$ because $t$ can approach zero. The first $x$-range and second $z$-range already cover $(x_\beta,\infty)$. Right continuity gives $\varphi(x_\beta)=L(x_\beta)$. We never apply Lemma~\ref{res:A} at the singular tilt $\beta$.

\emph{Conclusion.} For $k<0$, substituting the global affine formula into (2) also gives $K=ck$. Integrating $f'_+(u)=c\log u+C$ from $1$ to $u$ gives the stated generator with $A=C-c$, since finite convex functions are locally absolutely continuous. Conversely, the candidate objective is $c$ times the generating objective for every prior. It is strictly convex for $c>0$ and constant for $c=0$. \end{proof}

\medskip\noindent\textbf{Remark (reverse direction).} At $m=0$, reflection exchanges the directions and preserves $t$ and $k$. For $m>0$, even all $\theta\le0$ fail to identify the generator. Indeed $Z\ge(r+\rho t)e^{-b\theta}$ implies
\[
e^x\ge(r+\rho t)e^{-(a+b)\theta},\quad
e^y\ge r+\rho t,\quad e^z\ge(r+\rho t)e^{-b\theta-k}.
\]
All exceed $r_0=r\min(1,e^{-k})>0$. With $K=k$, adding $(r_0-u)_+^2$ to $u\log u$ preserves every such minimizer because the extra cost is nonnegative and vanishes there. This extends the ordinary example in Section 3.

\subsection*{Two experiments}

\begin{corollary}[two experiments with a nonconstant reward]\label{res:4}
Consider two experiments on the same three labeled actions with interior targets. Assume at least one statistic takes three distinct values and the other takes two or three. Suppose $\mathbf 1,s^{(1)},s^{(2)}$ are linearly independent. Suppose also that KL with a common nonconstant reward $R_0$ generates the observations for all positive priors in both experiments. The common rationalizing pairs $(f,R)$ are exactly those satisfying
\[
f(u)=c\,u\log u+A(u-1),\qquad R=cR_0+\gamma\mathbf 1,
\qquad c\ge0,\quad A,\gamma\in\mathbb R.
\]
This includes the case of two centered, equally spaced experiments.
\end{corollary}

\begin{proof} Use the feasible tangents $v_j$ from the proof of Corollary~\ref{res:2} and put $k_j=v_j\cdot R_0$. The contrast map $R\mapsto(v_1\cdot R,v_2\cdot R)$ has only constant vectors in its kernel. Since $R_0$ is nonconstant, at least one $k_j$ is nonzero. If any experiment with three distinct sites has nonzero contrast, Theorem~\ref{res:3} gives the asserted generator.

The only remaining case, after relabeling the experiments, has three distinct sites and $k_1=0$ in the first experiment, and two sites and $k_2\ne0$ in the second. Theorem~\ref{res:1} leaves at most the extra term $J(u-1)_+$ in the generator. We show that the second experiment forces $J=0$.

Let $i,\ell$ share a site in experiment 2. The constraint fixes $q_i+q_\ell=\mu$ for some $0<\mu<1$. Order the pair so that $v_2=e_i-e_\ell$ gives $k_2=R_{0,i}-R_{0,\ell}>0$, where $e_i$ denotes a coordinate vector. At the observed choice write $h_\nu=\log(q_\nu/p_\nu)$. The KL first-order condition and the mass constraint give
\[
h_i-h_\ell=k_2,\qquad e^{h_i}=\frac{\mu}{p_i+e^{-k_2}p_\ell}.
\]
The denominator ranges over $(0,1)$, since it is a strict convex combination of $1,e^{-k_2},0$ with arbitrary positive weights summing to one. Thus $h_i$ ranges over $(\log\mu,\infty)$. In particular, priors exist in both regimes below. Differentiating the candidate objective along $v_2$ gives
\[
R_i-R_\ell=
\begin{cases}
ck_2+J,&0<h_i<k_2,\\
ck_2,&h_i>k_2.
\end{cases}
\]
Indeed, the two moving ratios lie on opposite sides of one in the first regime and both exceed one in the second. The third coordinate is fixed, so even a corner there contributes no directional derivative. The same reward must work in both regimes, forcing $J=0$.

With the generator now known, stationarity along each $v_j$ gives $v_j\cdot R=ck_j$, including when $k_j=0$. Applying the same kernel identity to $R-cR_0$ gives $R-cR_0=\gamma\mathbf 1$. Conversely, the candidate objective on each feasible line equals $c$ times the generating objective minus $\gamma$, so every observed minimizer is preserved. \end{proof}

\medskip\noindent\textbf{Example (two binary statistics).} Take $s^{(1)}=(0,0,1)$ and $s^{(2)}=(0,1,0)$ with arbitrary targets in $(0,1)$ and $R_0=(1,0,0)$. The statistics are independent modulo constants. The first experiment fixes $q_3$ and the second fixes $q_2$. In each case action 1 shares a site with another action $\ell$, and at every KL choice $h_1-h_\ell=1$. For $0<\varepsilon<1/(2\pi)$ put
\[
f(u)=\int_1^u \bigl[\log t+\varepsilon\sin(2\pi\log t)\bigr]\,dt.
\]
Then $f(1)=0$ and $u f''(u)=1+2\pi\varepsilon\cos(2\pi\log u)$ is positive and nonconstant. Thus $f$ is strictly convex and is not a scaled KL generator modulo an affine term. Periodicity gives $f'(e^{h_1})-f'(e^{h_\ell})=1$, so the candidate with $R=R_0$ satisfies stationarity and has the same unique minimizer in both experiments for every positive prior. Hence independence alone does not guarantee identification, even with unique choices.

\section{Recovering rewards after calibration}

Once the cost is known to be $cD_{\mathrm{KL}}$ with $c>0$, one can use individual observations on larger action sets. The following is the equality-constrained, single-decision version of the reward-equivalence and rank arguments in \cite{SK,Ro,SKT}.

On $n$ actions let each system $B_jq=b_j$ include normalization. Observe positive probability vectors $p_j,q_j$ with $q_j$ feasible. Let the columns of $N_j$ be any basis of $\ker B_j$. A common reward $R$ must make each $q_j$ minimize
\[
cD_{\mathrm{KL}}(q\Vert p_j)-R\cdot q
\quad\text{over positive }q\text{ satisfying } B_jq=b_j.
\]

\begin{proposition}\label{res:5}
Compatibility of $w=R/c$ is equivalent to
\[
N_j^\top w=N_j^\top\log(q_j/p_j)\quad\text{for every }j.
\]
If consistent, the solution set is a translate of $\bigcap_j\operatorname{im} B_j^\top$. It determines $w$ modulo constants exactly when the vertically stacked matrix of the $N_j^\top$ has rank $n-1$.
\end{proposition}

\begin{proof} The gradient divided by $c$ is $\log(q_j/p_j)+\mathbf 1-w$. Normalization implies $N_j^\top\mathbf 1=0$. Vanishing along every feasible direction is necessary by positivity and sufficient by convexity. The kernel of the stacked matrix is the stated intersection and contains $\mathbf 1$, giving the rank criterion. \end{proof}

\section{Scope}

The generating family is KL with a fixed linear reward. Equivalence between two arbitrary non-KL models is outside this classification. The results concern exact choices. For example, fix $0<t<1$ and $k=0$. As $m\downarrow0$, the positive solution of $Z(t,\theta)=1$ tends to zero. Indeed $Z$ initially decreases for $m>0$, while at every fixed positive tilt its centered limit exceeds one by strict Jensen. Thus the interval of positive tilts with $z<0$ shrinks to zero. The argument gives no uniform error bound near the centered case.

\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) developed the arguments and drafted and revised the manuscript. Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro reviewed six successive drafts. The first Claude report suggested the earlier smoothing proof, the negative-contrast extension and the examples involving repeated sites and different middle actions. ChatGPT developed the positive-contrast argument. In the second round of review, both Claude and Gemini identified an error in the zero-tilt formula for that argument. The second Claude report suggested the one-sided extension, the reverse-direction example and the connection to the Pexider equation. The third Claude report suggested expanding the comparison with [BDP] and clarifying test direction, uniqueness and the two-experiment result. The fourth Claude report identified a missing hypothesis in the abstract, proposed the extension to one binary statistic in Corollary 4 and supplied the periodic counterexample for two binary statistics. The fifth Claude report suggested allowing a binary statistic in Corollary 2. ChatGPT verified the extension and added the converse using the two contrast equations. The sixth Claude report suggested clarifying the example and the directional argument in Corollary 2 and reusing its notation in Corollary 4.
\end{document}